\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{103F52}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PBD}{\mathrm{PBD}}
\newcommand{\Q}{Q_{1(6)}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\begin{document}
\begin{center}
{\color{ink}\LARGE\bfseries Pairwise balanced designs with prime power\\[4pt]
block sizes congruent to 1 modulo 6:\\[4pt]
the orders 445, 451 and 781\par}
\vspace{9pt}
{\large Christopher Nelson}\\[2pt]
Multitude Observatory - Multipass AI LLC\\
{\small ORCID \href{https://orcid.org/0009-0008-1359-2574}{0009-0008-1359-2574}}
\end{center}
\begin{abstract}
Let $\Q$ be the set of prime powers congruent to $1$ modulo $6$. A pairwise balanced design $\PBD(v,\Q)$ is known to exist for every $v\equiv 1\pmod 6$ except $v=55$ and possibly $21$ further values of $v$, of which an earlier paper settled six. We give explicit designs for three more: $v=445$, $451$ and $781$. Each is developed from a few base blocks in an abelian group of order $432$, $432$ and $732$, with $13$, $19$ and $49$ points at infinity. For $v=451$ one of the designs has one block of size $19$ and all its other blocks have size $7$; for $v=781$ one of them has blocks of sizes $7$ and $13$ only. For $v=445$ two base blocks of size six share one set of twelve points at infinity, a small extension of the usual development, which we state and prove. The $34$ base blocks are generated by $26$ lines, which are printed in the paper and supplied as data, with separately written programs that rebuild the designs and check them against the definition.
\end{abstract}

\section{Definitions and result}

Let $K$ be a set of positive integers. A \emph{pairwise balanced design} $\PBD(v,K)$ is a set of $v$ points with a set of subsets of the points, called blocks, such that the size of every block is in $K$ and every two distinct points lie together in exactly one block. Let
\[ \Q=\{q : q \text{ is a prime power},\ q\equiv 1 \pmod 6\}=\{7,13,19,25,31,37,43,49,61,67,\dots\}. \]
The notation is that of Dukes and Lamken \cite{DL}.

\begin{theorem}\label{main}
There is a $\PBD(v,\Q)$ for each $v\in\{445,451,781\}$. More exactly, there are pairwise balanced designs with the numbers of blocks of each size shown in Table~\ref{profiles}.
\end{theorem}

\begin{table}[ht]
\centering
\begin{tabular}{rrrrrr}
\toprule
$v$ & $7$ & $13$ & $19$ & $37$ & $49$\\
\midrule
$445$ & $4320$ & $1$ & & $12$ & \\
$451$ & $4320$ & & $1$ & & $9$\\
$451$ & $4824$ & & $1$ & & \\
$781$ & $8784$ & $1525$ & & & $1$\\
$781$ & $8840$ & $1525$ & & & \\
\bottomrule
\end{tabular}
\caption{The designs of Theorem~\ref{main}: the number of blocks of each size. There are two designs for $v=451$ and two for $v=781$.}\label{profiles}
\end{table}

The proof is by explicit designs. Lemma~\ref{lemma} in Section~\ref{lem} turns a list of base blocks in an abelian group into a pairwise balanced design, Section~\ref{data} gives the base blocks, and Section~\ref{check} describes the programs that check them.

\begin{corollary}\label{cor}
There is a $\PBD(v,\Q)$ for every $v\equiv 1\pmod 6$ with $v\ge 7$, except $v=55$ and except possibly
\[ v\in\{115,145,205,235,265,355,391,415,745,799,805,1315\}. \]
\end{corollary}

\begin{proof}
This is Theorem~4.1 of \cite{DL}, quoted in Section~\ref{known}, with the six values of \cite{N} and the three values of Theorem~\ref{main} taken off its list.
\end{proof}

\begin{remark}\label{khor}
A data set of Khoruzhii \cite{K} contains Steiner systems $S(2,7,799)$ and $S(2,7,805)$, which are designs $\PBD(799,\{7\})$ and $\PBD(805,\{7\})$. That result is Khoruzhii's. Remark~3 of \cite{N} reports a test of the two block lists by one program. If they are accepted, the values $799$ and $805$ leave the list of Corollary~\ref{cor} as well, and ten values remain. Nothing in this paper depends on it.
\end{remark}

\section{What was known}\label{known}

Mullin and Stinson \cite{MS} constructed pairwise balanced designs whose block sizes are prime powers congruent to $1$ modulo $6$ on $n$ points for every $n\equiv 1\pmod 6$ with $n\ge 1927$, and for smaller $n$ with at most $31$ possible exceptions. The $31$ values are printed by Stinson and Zhu \cite[Theorem~1.1]{SZ}; they include $445$, $451$ and $781$. According to the introduction of Greig, Gr\"uttm\"uller and Hartmann \cite{GGH}, Greig later removed nine of the $31$ values. The current statement is Theorem~4.1 of Dukes and Lamken \cite{DL}, which they give with a reference to Section~IV.3.23 of the \emph{Handbook of Combinatorial Designs} (second edition, 2007): there exists a $\PBD(v,\Q)$ for all $v\equiv 1\pmod 6$, except for $v=55$ and possibly $v\in\mathcal E_1$, where
\begin{multline*}
\mathcal E_1=\{115,145,205,235,265,319,355,391,415,445,451,493,649,667,685,697,\\
745,781,799,805,1315\}.
\end{multline*}
The paper \cite{N} gave designs for $v=319$, $493$, $649$, $667$, $685$ and $697$. The three values of Theorem~\ref{main} are on the lists of \cite{SZ} and \cite{DL}, so they have been possible exceptions for more than thirty years. Theorem~\ref{main} is new as far as we could find; Section~\ref{limits} says where we looked.

Lemma~\ref{lemma} is not new in substance. It is the classical development of base blocks whose differences cover the elements of a group outside a subgroup, with points at infinity added to parallel classes. In \cite{N} every parallel class came from the translates of one base block. Here a parallel class may come from the translates of several base blocks together, in the way two short base blocks can make up one parallel class of a resolvable design. That is the only difference, and it is used for $v=445$.

\section{The lemma}\label{lem}

\begin{lemma}\label{lemma}
Let $K$ be a set of positive integers, $G$ a finite abelian group of order $n$, written additively, and $S$ a subgroup of $G$ of order $g$. Let $R_1,\dots,R_m$ be subsets of $G$ with at least two elements each, the base blocks. Let $B_1,\dots,B_r$ be pairwise disjoint nonempty subsets of $\{1,\dots,m\}$, the batches. For each batch $B_j$ let $P_j$ be a homomorphism from $G$ onto a finite abelian group $D_j$ of order $d_j$, and for each $i\in B_j$ let $c_i$ be an element of $D_j$. Put $h=1+d_1+\dots+d_r$. Suppose that
\begin{enumerate}
\item[(a)] the list of all differences $x-y$, taken over all $i$ and all ordered pairs $(x,y)$ of distinct elements of $R_i$, contains every element of $G\setminus S$ exactly once and no element of $S$;
\item[(b)] for each $j$, the list of all values $P_j(x)+c_i$, taken over all $i\in B_j$ and all $x\in R_i$, contains every element of $D_j$ exactly once;
\item[(c)] $g+1\in K$; $|R_i|+1\in K$ for every $i$ that is in a batch; $|R_i|\in K$ for every $i$ that is in no batch; and $h=1$ or $h\in K$.
\end{enumerate}
Then there is a $\PBD(n+h,K)$. It has $n/g$ blocks of size $g+1$, for each $i$ in a batch it has $n$ blocks of size $|R_i|+1$, for each $i$ in no batch it has $n$ blocks of size $|R_i|$, and if $h>1$ it has one more block, of size $h$.
\end{lemma}

\begin{proof}
The points are the elements of $G$, one point $\infty$, and a point $(j,z)$ for each $j\in\{1,\dots,r\}$ and each $z\in D_j$. That is $n+h$ points; call the last $h$ of them the points at infinity. The blocks are
\begin{enumerate}
\item[(i)] $C\cup\{\infty\}$ for every coset $C$ of $S$ in $G$;
\item[(ii)] $R_i+t$ for every $i$ in no batch and every $t\in G$;
\item[(iii)] $(R_i+t)\cup\{(j,P_j(t)-c_i)\}$ for every $j$, every $i\in B_j$ and every $t\in G$;
\item[(iv)] the set of all points at infinity, if $h>1$.
\end{enumerate}
Their sizes are $g+1$, $|R_i|$, $|R_i|+1$ and $h$, all in $K$ by (c), and their numbers are as stated. Every block of kind (i), (ii) or (iii) contains at most one point at infinity. We count the blocks through each pair of distinct points.

\emph{Two elements $u,w$ of $G$ with $u-w\in S$.} They lie in one coset of $S$, hence in one block of kind (i). If both were in a translate $R_i+t$, then $u-w$ would be a difference of two distinct elements of $R_i$, which is not in $S$ by (a). So they are in exactly one block.

\emph{Two elements $u,w$ of $G$ with $u-w\notin S$.} They are in no common block of kind (i). Both lie in $R_i+t$ exactly when $u=x+t$ and $w=y+t$ for some distinct $x,y\in R_i$, that is, when $x-y=u-w$ and $t=u-x$. By (a) there is exactly one choice of $i$ and of the ordered pair $(x,y)$ with $x-y=u-w$, and it determines $t$. So $u$ and $w$ are in exactly one block, of kind (ii) or (iii).

\emph{An element $u$ of $G$ and $\infty$.} Only blocks of kind (i) contain both, and $u$ is in one coset.

\emph{An element $u$ of $G$ and a point $(j,z)$.} Only blocks of kind (iii) with $i\in B_j$ can contain both, and the block for $(i,t)$ does so exactly when $u-t\in R_i$ and $P_j(t)-c_i=z$. Put $x=u-t$. Since $P_j$ is a homomorphism, the conditions say $x\in R_i$ and $P_j(x)+c_i=P_j(u)-z$. By (b) there is exactly one pair $(i,x)$ with $i\in B_j$, $x\in R_i$ and this value, and it determines $t=u-x$. So $u$ and $(j,z)$ are in exactly one block.

\emph{Two points at infinity.} They are together in the block of kind (iv) and in no other block.

Finally, the blocks listed under (ii) and (iii) are distinct sets: each contains two elements of $G$, and two elements of $G$ were shown to lie in the block for exactly one pair $(i,t)$.
\end{proof}

Condition (b) implies $\sum_{i\in B_j}|R_i|=d_j$. When every batch has one base block and every $c_i$ is zero, (b) says that $P_j$ maps $R_i$ bijectively onto $D_j$, and Lemma~\ref{lemma} is the lemma of \cite{N}.

\section{The base blocks}\label{data}

In each case an element of $G$ is written as one integer, as described below, and a base block is a line of such integers. The files \texttt{445.txt}, \texttt{451.txt} and \texttt{781.txt} supplied with the paper have exactly the lines printed here.

\subsection{$v=445$}

Let $G=\Z_3^3\times\Z_4^2$, of order $n=432$. The element $(a,b,z,x,y)$, with $a,b,z\in\{0,1,2\}$ and $x,y\in\{0,1,2,3\}$, is written $144a+48b+16z+4x+y$. Let $S$ be the set of elements with $a=0$ and with $x$ and $y$ even, a subgroup of order $g=36$. Let
\[ T(a,b,z,x,y)=(a,\ b+a,\ z+b,\ -y,\ x-y), \]
an automorphism of $G$ with $T^3=1$. It serves only to write the base blocks down briefly.
\begin{verbatim}
35 37 44 193 271 148
129 127 100 393 381 302
0 267 151 198 339 309 412
0 187 231 246 305 415 340
0 1 36 237 146 345 296
0 17 55 247 180 348 327
\end{verbatim}
The base blocks are the first four lines, and each of the last two lines together with its images under $T$ and $T^2$: two base blocks of size $6$ and eight of size $7$, ten in all. There is one batch, formed by the two base blocks of size $6$, with $D=\Z_{12}$,
\[ P(a,b,z,x,y)=3x+8z \bmod 12, \]
and $c=0$ for the first line and $c=5$ for the second. The map $P$ is well defined and a homomorphism because $4\cdot 3\equiv 0$ and $3\cdot 8\equiv 0 \pmod{12}$, and it is onto because $P(0,0,1,1,0)=11$ generates $\Z_{12}$. On the first line $P$ takes the values $4,7,1,0,5,3$, and on the second line $P+5$ takes the values $9,10,8,11,6,2$: together every element of $\Z_{12}$ once, which is condition (b). The number of differences is $2\cdot 30+8\cdot 42=396=432-36$, and $h=1+12=13$.

\subsection{$v=451$}

Let $G=\Z_3^3\times\Z_2^4$, of order $n=432$. Write an element as $(a,b,z,w)$ with $a,b,z\in\{0,1,2\}$ and $w=(p,q)$, where $p$ and $q$ are elements of $\Z_2^2$ written as the integers $0,1,2,3$ in binary, so that addition of $p$'s and of $q$'s is the bitwise exclusive or. The element is written $144a+48b+16z+4p+q$. Let $S$ be the set of elements with $a=b=0$, a subgroup of order $g=48$; its labels are $0,\dots,47$. Let $\ell$ be the automorphism of $\Z_2^2$ with $\ell(1)=2$, $\ell(2)=3$, $\ell(3)=1$, and let
\[ T(a,b,z,(p,q))=(a,\ b+a,\ z+b,\ (\ell(p),\ell(q))), \]
an automorphism of $G$ with $T^3=1$.
\begin{verbatim}
0 164 216 284 289 386 371
0 166 219 285 325 426 367
0 189 230 251 327 425 366
0 185 238 247 320 416 352
0 49 100 250 161 316 357
0 50 205 257 356 385
\end{verbatim}
The base blocks are the first four lines, the fifth line with its images under $T$ and $T^2$, and the sixth line $R$ with its images $TR$ and $T^2R$: seven base blocks of size $7$ and three of size $6$. Each of $R$, $TR$, $T^2R$ is a batch by itself, with $c=0$ and $D=\Z_2\times\Z_3$. For $R$ the homomorphism is
\[ \pi(a,b,z,(p,q))=(q \bmod 2,\ b+z \bmod 3), \]
where $q\bmod 2$ is the last binary digit of $q$; for $T^kR$ it is $\pi\circ T^{-k}$. Writing $(e,f)\in\Z_2\times\Z_3$ as $3e+f$, the values of $\pi$ on $R$ are $0,1,4,3,2,5$ in the printed order, so $\pi$ is a bijection from $R$ to $D$, and then $\pi\circ T^{-k}$ is a bijection from $T^kR$ to $D$. That is condition (b). The number of differences is $7\cdot 42+3\cdot 30=384=432-48$, and $h=1+3\cdot 6=19$.

\subsection{$v=781$}

Let $G=\Z_{61}\times\Z_2\times\Z_2\times\Z_3$, of order $n=732$. The element $(a,u,w,z)$ is written $12a+6u+3w+z$. Let $S$ be the set of elements with $a=0$, a subgroup of order $g=12$; its labels are $0,\dots,11$. The first line below gives $v$ and the orders of the cyclic factors; the other fourteen lines are the base blocks, each after a tag.
\begin{verbatim}
781 61 2,2,3
123 204 457 74 255 352 137 102 523 128 633 70 59
123 444 649 374 711 424 341 30 319 404 165 574 23
- 0 129 95 209 223 256 494
- 0 105 371 461 619 352 542
- 0 525 299 77 643 136 434
- 0 119 683 695 272 512 704
- 0 99 519 123 141 261 357
- 0 89 365 293 151 415 187
- 0 195 303 243 341 713 425
- 0 20 164 572 286 670 538
13 279 664 533 477 238 47
13 0 49 710 78 250 263
13 0 625 422 210 202 359
13 0 61 338 462 310 143
\end{verbatim}
A base block with a dash is in no batch. Each tagged base block is a batch by itself, with $c=0$: for the tag \texttt{123} the homomorphism is $(a,u,w,z)\mapsto(u,w,z)$ onto $\Z_2\times\Z_2\times\Z_3$, and for the tag \texttt{13} it is $(a,u,w,z)\mapsto(u,z)$ onto $\Z_2\times\Z_3$. Condition (b) says that each of these maps is a bijection on its base block; for example the labels of the first tagged block are $0,1,2,3,4,5,6,7,8,9,10,11$ modulo $12$ in some order. There are two base blocks of size $12$, four of size $6$ and eight of size $7$. The number of differences is $2\cdot 132+4\cdot 30+8\cdot 42=720=732-12$, and $h=1+2\cdot 12+4\cdot 6=49$. This case is in the form of the lemma of \cite{N}, and \texttt{781.txt} is in the format of the data file of that paper.

\subsection{Proof of Theorem~\ref{main}}

\begin{proof}
In each of the three cases the conditions of Lemma~\ref{lemma} hold with $K=\Q$. Condition (c): $g+1$ is $37$, $49$ and $13$; a base block in a batch has size $6$ or $12$, so $|R_i|+1$ is $7$ or $13$; every other base block has size $7$; and $h$ is $13$, $19$ and $49$. Condition (b) was shown above, up to the finite statement that the listed values are as said. Condition (a) is a finite statement about the $10$, $10$ and $14$ base blocks: their $396$, $384$ and $720$ differences are distinct and none is in $S$. The programs of Section~\ref{check} check (a) and (b) by listing all the differences and all the values; this can also be done by hand from the lines above.

The numbers of blocks follow from the last sentence of Lemma~\ref{lemma}. For $v=445$: $432/36=12$ blocks of size $37$, $2\cdot 432+8\cdot 432=4320$ blocks of size $7$, and one block of size $13$. For $v=451$: $432/48=9$ blocks of size $49$, $3\cdot 432+7\cdot 432=4320$ blocks of size $7$, and one block of size $19$. For $v=781$: $732/12+2\cdot 732=1525$ blocks of size $13$, $4\cdot 732+8\cdot 732=8784$ blocks of size $7$, and one block of size $49$.

For the second designs with $v=451$ and $v=781$, replace each block of size $49$ by the $56$ lines of an affine plane of order $7$ on its points: name the points $(x,y)$ with $x,y\in\Z_7$ and take the seven sets $x=a$ and the $49$ sets $y=mx+b$. Two points with the same $x$ are on one set of the first kind and on none of the second; two points with different $x$ determine $m$ and $b$. So every pair of points of the block is in exactly one line, and all other pairs are untouched. This adds $9\cdot 56=504$ blocks of size $7$ for $v=451$ and $56$ for $v=781$.
\end{proof}

So the second design for $v=451$ has a single block larger than $7$, of size $19$, and the second design for $v=781$ is a $\PBD(781,\{7,13\})$.

\section{The check}\label{check}

Four programs are supplied with the paper, together with the three data files. All need Python~3.9 or later and nothing else, and all read the data files from their own folder.

\texttt{verify445.py}, \texttt{verify451.py} and \texttt{verify781.py} were written by the AI model that found the designs. Each builds the base blocks as in Section~\ref{data}, compares the list of differences with the list of elements of $G\setminus S$, checks condition (b), writes out the blocks as in the proof of Lemma~\ref{lemma}, checks that the blocks through each point at infinity, other than the block of all points at infinity, partition $G$, and counts every unordered pair of points of the full design; \texttt{verify445.py} also checks that $T$ and $P$ are homomorphisms, and \texttt{verify451.py} that $T$ is. Run as \texttt{python -I -S verify445.py}, and likewise for the others, they end with the line \texttt{PASS} after printing
{\small
\begin{verbatim}
396 ordered differences and joint transversal OK
{37: 12, 7: 4320, 13: 1} 4333 blocks, 13 partitions, 93096 outside pairs, 98790 pairs

384 ordered differences and three transversals OK
{49: 9, 7: 4320, 19: 1} 4330 blocks, 19 partitions, 93096 outside pairs, 101475 pairs
{7: 4824, 19: 1} 4825 blocks, 19 partitions, 93096 outside pairs, 101475 pairs

720 ordered differences, 49 partitions, outside pairs 267546
781 10310 {7: 8784, 13: 1525, 49: 1} pairs 304590
781refined 10365 {7: 8840, 13: 1525} pairs 304590
\end{verbatim}
}
With \texttt{-{}-export} \emph{folder} they also write the five block lists there as JSON files, on the points $0,\dots,v-1$.

\texttt{check.py} was written separately by another AI model, from the definition and from the statement of Lemma~\ref{lemma}, and uses no code of the other three. For each case it checks that $S$ is a subgroup, compares the multiset of differences with the full expected multiset, checks that every map $P_j$ is a homomorphism and that condition (b) holds, writes out the blocks, and tests each of the five designs against the definition by two routines: a table of unordered pairs in which no pair may be marked twice and all must be marked, and, for every point, a test that the blocks through it are disjoint outside it and together contain all points. Block sizes are tested against prime powers congruent to $1$ modulo $6$ found by trial division, and the numbers of blocks of each size against Table~\ref{profiles}. It also runs controls that must pass (among them the affine plane of order $7$) and $52$ damaged inputs that must be refused (among them a deleted block, a repeated block, two points exchanged, block sizes $55$, $85$ and $91$, and for each case a changed label and a missing base block; for $v=445$ the wrong constants $c$ and a map that is no homomorphism). Run as \texttt{python -I -S check.py}, it prints for each case a hash of the data file and the lines
{\small
\begin{verbatim}
v=445
   (H) 396 ordered differences: G minus S once each, S never; maps and batches exact
   (E) plain   7:4320 13:1 37:12  4333 blocks, 98790 pairs each once, two routines
   (P) 13 new points, each a partition of the 432 old points
v=451
   (H) 384 ordered differences: G minus S once each, S never; maps and batches exact
   (E) plain   7:4320 19:1 49:9  4330 blocks, 101475 pairs each once, two routines
   (E) refined 7:4824 19:1  4825 blocks, 101475 pairs each once, two routines
   (P) 19 new points, each a partition of the 432 old points
v=781
   (H) 720 ordered differences: G minus S once each, S never; maps and batches exact
   (E) plain   7:8784 13:1525 49:1  10310 blocks, 304590 pairs each once, two routines
   (E) refined 7:8840 13:1525  10365 blocks, 304590 pairs each once, two routines
   (P) 49 new points, each a partition of the 732 old points
controls: 8 passed, 52 refused
total pairs counted in the five designs: 910920
RESULT: PASS  (445, 451, 781: hypotheses, five designs, partitions, refinements)
\end{verbatim}
}
(the hash follows \texttt{v=445} on the same line, and so on). Given a folder as argument, \texttt{check.py} also reads the JSON files that the other three programs exported there, tests them against the definition, and reports whether each has the same set of blocks as its own; it does for all five. The four programs together run in under a minute.

A reader who trusts none of the programs needs only the definition: the exported files are plain lists of blocks, and any program that counts pairs can test them.

\section{Limits}\label{limits}

The result is the existence of a $\PBD(v,\Q)$ for three values of $v$, and no more. Nothing is shown for the other twelve values in Corollary~\ref{cor}. Nothing is claimed about uniqueness, about the number of designs, or about a search having been exhaustive. Only the second design for $v=451$ has a single block larger than $7$. The design for $v=445$ has twelve blocks of size $37$ and one of size $13$, and both designs for $v=781$ have $1525$ blocks of size $13$. The partitions of $G$ mentioned in Section~\ref{check} belong to the points at infinity; no resolution of the whole design is claimed. The base blocks were found by computer search; no family for infinitely many $v$ is given, and Lemma~\ref{lemma} is not claimed as new.

The proof of Theorem~\ref{main} rests on Lemma~\ref{lemma}, which is proved above, and on finite counts done by programs. The programs were written by two AI models (a third wrote one more program for $v=781$, not supplied here), and they agree, but none of this is formalised in a proof assistant and the paper has not been refereed.

Theorem~4.1 of \cite{DL} was read in the arXiv version of 2021, which was still the only arXiv version on 31 December 2026; we did not read the journal version of 2022, nor the Handbook section it refers to. Corollary~\ref{cor} depends on that theorem as quoted and on \cite{N}, a paper from the same source as this one, which has not been refereed either. On the same day, searches of arXiv, of Hexagon and of the web found no construction for any of the three values. A search cannot show that no earlier construction exists.

\section{How this work was made}\label{made}

Multitude, an autonomous research system, produced this work without a human mathematician. OpenAI gpt-6.3-astra found the designs for $v=445$ and $v=451$ by computer search, and obtained the design for $v=781$ from the output of a search program written by Google gemini-4-neon; it put the three designs into the form of Lemma~\ref{lemma}, stated the lemma, and wrote the three programs \texttt{verify445.py}, \texttt{verify451.py} and \texttt{verify781.py}. Google gemini-4-neon checked the designs for $v=781$ with a program of its own. Anthropic claude-fable-5-2 checked the combined statement for all three values, including the proof of the lemma, wrote the program \texttt{check.py}, and wrote this paper. These are checks by AI models, not by a referee. Christopher Nelson set up the system and authorised it to deposit papers that pass its checks, and has not checked the mathematics.


\begin{thebibliography}{9}
\bibitem{DL} P. J. Dukes and E. R. Lamken, An update on the existence of Kirkman triple systems with Steiner triple systems as subdesigns, \emph{J. Combin. Des.} 30 (2022), 581--608, \href{https://doi.org/10.1002/jcd.21844}{doi:10.1002/jcd.21844}; cited from \href{https://arxiv.org/abs/2110.07874v1}{arXiv:2110.07874v1} (2021).
\bibitem{GGH} M. Greig, M. Gr\"uttm\"uller and S. Hartmann, Pairwise balanced designs whose block size set contains seven and thirteen, \emph{J. Combin. Des.} 15 (2007), 283--314. \href{https://doi.org/10.1002/jcd.20140}{doi:10.1002/jcd.20140}
\bibitem{K} K. Khoruzhii, Steiner Systems $S(2,7,n)$, data set, version 1.0, Zenodo, 12 December 2026. \href{https://doi.org/10.5281/zenodo.25128112}{doi:10.5281/zenodo.25128112}
\bibitem{MS} R. C. Mullin and D. R. Stinson, Pairwise balanced designs with block sizes $6t+1$, \emph{Graphs Combin.} 3 (1987), 365--377. \href{https://doi.org/10.1007/BF01788559}{doi:10.1007/BF01788559}
\bibitem{N} C. Nelson, Pairwise balanced designs with prime power block sizes congruent to 1 modulo 6: six of the possible exceptions, Hexagon preprint 2612.12667v1, 30 December 2026. \url{https://hexagonmath.org/abs/2612.12667v1}
\bibitem{SZ} D. R. Stinson and L. Zhu, Orthogonal Steiner triple systems of order $6m+3$, \emph{Ars Combin.} 31 (1991), 33--63. \url{https://combinatorialpress.com/article/ars/Volume%20031/volume-31-paper-4.pdf}
\end{thebibliography}
\end{document}